\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[letterpaper,margin=1.04in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Additive energy and the exceptional set in Goldbach's problem},
  pdfauthor={Wren Aquila}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathcal E}
\newcommand{\ee}{\mathrm e}
\newcommand{\ind}{\mathbf 1}
\newcommand{\GRH}{the generalized Riemann hypothesis for all Dirichlet
  \(L\)-functions, including the Riemann zeta function}
\title{Additive energy and the exceptional set\\in Goldbach's problem}
\author{Wren Aquila}
\date{6 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Assume the generalized Riemann hypothesis for Dirichlet \(L\)-functions,
including \(\zeta(s)\). For every fixed \(\beta<1/4\), the number of even
integers up to \(X\) that fail to be sums of two primes is
\(O_\beta(\sqrt X\exp\{-(\log X)^\beta\})\). A public Lean repository of
Alpha Squared Labs, posted earlier, states the stronger bound
\(O_\varepsilon(X^{69/200+\varepsilon})\) under the same hypothesis.
A mean-square estimate for
primes in short arithmetic progressions bounds the additive energy of each
subset of the exceptions from below. We apply it first at stride one and
then on a progression obtained from a containment theorem of Konyagin.
Assuming also Theorem~1.4 of Raghavan's 2026 preprint, the exponential
factor becomes \(\exp\{-c\sqrt{\log X}/\log\log X\}\).
At stride two it also gives the following conclusion for every large
even \(N\). Almost every prime \(\ell\le M\) admits a representation
\(N=p_1+p_2+2\ell^2\), where one may take
\(M=(\log N)^5(\log\log N)^2\log\log\log N\).
\end{abstract}

\section{Results}

Let \(E(X)\) count the even integers \(v\) in \([4,X]\) for which
\(v=p+p'\) has no solution in primes, and let \(\pi(x)\) count the
primes up to \(x\). In this paper GRH means the
generalized Riemann hypothesis for every Dirichlet \(L\)-function,
including \(\zeta(s)\).

\begin{theorem}\label{thm:global}
Assume \GRH. For every fixed real \(\beta<1/4\) and every \(X\ge4\),
\begin{equation}\label{eq:global}
 E(X)\ll_\beta \sqrt X\,\exp\{-(\log X)^\beta\}.
\end{equation}
In particular, \(E(X)\ll_B \sqrt X/(\log X)^B\) for every fixed \(B>0\).
\end{theorem}

Under GRH, Hardy and Littlewood \cite[Theorem~B, p.~55]{HL} obtained
\(E(X)\ll_\varepsilon X^{1/2+\varepsilon}\). In 1992 Goldston obtained
\(E(X)\ll\sqrt X(\log X)^4\) \cite[p.~122, following Corollary~3.1,
and (8.5) on p.~152]{Goldston}. The third logarithmic power follows
from the 1993 short-interval result of Kaczorowski, Perelli and Pintz
\cite[Corollary]{KPP}. Under GRH they bound the number of exceptions
in \((x,x+H]\) by \(O(\sqrt H(\log x)^3)\) for \(H\le x\) with
\(H/(\log x)^6\to\infty\). Taking \(H=x\) and summing dyadically gives
\(E(X)\ll\sqrt X(\log X)^3\). Their corrigendum \cite{KPPcorr}
credits Goldston with the correction to their (18). Languasco and
Perelli \cite[\S5, (26), pp.~359--360]{LP} treat the endpoints in
Lemma~1 of \cite{KPP} and recover the corollary under GRH.
Bhowmik and Halupczok state \(E(x)\ll x^{1/2}\log x\) under the
Riemann hypothesis for \(\zeta(s)\) \cite[\S3.3 of the preprint]{BH}.
A public Lean repository of Alpha Squared Labs \cite{ASL}, posted on
28 November 2026 before version~1 of this paper, states
\(E(X)\ll_\varepsilon X^{69/200+\varepsilon}\) under GRH, with a proof
formalised in Lean, and also the simpler bound
\(E(X)\ll_\varepsilon X^{2/5+\varepsilon}\). Both bounds are stronger
than Theorem~\ref{thm:global} and than the conditional bound in
Section~\ref{sec:inverse}. Later works state further bounds. Under GRH,
Karalis and Cleveland \cite[Theorem~2]{KarC} state
\(E(X)\ll\sqrt X\exp\{-c\sqrt{\log X}\}\) for \(X\ge3\), with an
absolute constant \(c>0\). This bound also contains
Theorem~\ref{thm:global} and that conditional bound. Droll
\cite[Theorem~1.1]{Droll} states \(E(X)\ll_\theta X^\theta\) for every
\(\theta>29/225\), without hypotheses. Its proof uses GRH, for which he
cites the Lean proof announced by Alp\"oge (see the Remark at the end of
this paper). A Lean repository of Droll \cite{DrollLean} states the
exponent \(17/131\) for \(E(X)\), with existential constants. Its proofs
also take GRH from that announced proof.

Languasco and Perelli's hypothesis \(\mathrm{GMC}(\theta)\) adds a
pair-correlation bound for zeros across Dirichlet characters to GRH.
For fixed \(0<\theta\le 1/2\) they obtain \(O_\varepsilon(X^\varepsilon)\)
exceptions in \([X,X+X^{2\theta}]\) and
\(O_\varepsilon(X^{1-2\theta+\varepsilon})\) in \([X,2X]\)
\cite[(4) and Corollary~1, pp.~350--351]{LP}.
Summing the latter bound gives \(E(X)\ll_\varepsilon X^{1-2\theta+\varepsilon}\).
Under GRH and their Dirichlet ratios conjecture
\(\mathrm{RC}_D(\omega_D)\) for all primitive conductors, with fixed
\(\omega_D>0\), Gou, Wang and Xu obtain a Goldbach asymptotic for every
even total, giving \(E(X)\ll 1\) \cite[Theorem~1.1, (1.3)]{GWX}.

\begin{corollary}\label{cor:square}
Assume \GRH. Let \(N\) tend to infinity through even integers, put
\(L=\log N\), and let \(M=M(N)\) be a positive integer with
\[
  M\le \frac{\sqrt N}{8L^4},\qquad
  \frac{M}{L^5(\log(2M))^2}\longrightarrow\infty .
\]
For all but \(o(\pi(M))\) primes \(\ell\le M\), there exist primes
\(p_1\in[N/10,N/6]\) and \(p_2>p_1\) such that
\(N=p_1+p_2+2\ell^2\). In particular, one may take
\[
 M=\left\lceil L^5(\log L)^2\log\log L\right\rceil ,
\]
or replace the last factor by any more slowly diverging positive function.
\end{corollary}

For the displayed choice of \(M\), the exceptional proportion is
\(O((\log\log\log N)^{-1/4})\). Perelli \cite[Corollary~1]{Perelli}
studied Goldbach exceptions among the values of a fixed polynomial.
Br\"udern, Kawada and Wooley \cite[Theorem~1]{BKW} bounded the number
of exceptional indices using mean values of their exponential sum.
Alth\"ofer, Chen, Perelli and Pintz give further bounds for polynomial
values \cite[Theorem~1]{ACPP}. Corollary~\ref{cor:square} fixes \(N\)
and varies the prime-square shift with \(\ell\le M\).

For a finite set \(D\subset\Z\) write
\(\E(D)=\#\{(u,v,w,t)\in D^4:u+v=w+t\}\).
It is always at most \(|D|^3\), since three entries determine the fourth.
The next estimate supplies the reverse constraint at a missing total.
Its uniformity in the initial point and stride will allow both to depend
on the exceptional set.

\begin{proposition}\label{prop:energy}
Assume \GRH. Let \(X\) be sufficiently large, \(L=\log X\), and
\(R=\lfloor\sqrt X/L^4\rfloor\). Let \(a\in\Z\) and \(q,H\ge1\) be
integers with \(qH\le X/1000\). Suppose \(D\subset[-H,H]\cap\Z\)
and every \(a+qk\), \(k\in D\), is even, belongs to \([X/2,X]\),
and has no representation \(p+p'\) with \(p\in[X/10,X/6]\) and \(p'\) prime.
Then
\begin{equation}\label{eq:energy}
    |D|^4\ll L^{12}\sqrt H\,\E(D).
\end{equation}
If \(2q\sqrt H\le R\), the factor \(L^{12}\) can be replaced by \(L^5\).
The constants are absolute.
\end{proposition}

At stride one, \eqref{eq:energy} gives an energy refinement of the
short-interval count in \cite{KPP}. It bounds each exceptional subset
in terms of its own energy and gives \(|D|\ll L^{12}\sqrt H\) on
using \(\E(D)\le |D|^3\). Li and Liu assume that all nontrivial zeros
of primitive Dirichlet \(L\)-functions, including \(\zeta(s)\), satisfy
\(\Re\rho\le\Theta\), for a fixed
\(1/2\le\Theta<11/12\). Their minor-arc fourth moment gives
\(E(X)\ll_\Theta\sqrt X(\log X)^{100}\)
\cite[Theorems~1 and~2]{LL}. Earlier, under a common fixed zero-free
half-plane \(\Re s>\Theta\) with \(\Theta<1\), Pintz and Alth\"ofer
obtained \(E(X)\ll_{\Theta,\varepsilon}X^{7/12+\varepsilon}\)
\cite[Theorem~1]{PA}.

The fourth moment of the exceptional set itself occurs in Alth\"ofer,
Chen, Perelli and Pintz \cite[(4.3)--(4.6)]{ACPP}. For an arbitrary
set \(A\) of even Goldbach exceptions in \((X/2,X]\), take their
exponent to be four and put \(K_A(\alpha)=\sum_{v\in A}e^{-2\pi i v\alpha}\).
Let \(I_j(\mathfrak a)=\int_{\mathfrak a}|S_w(\alpha)|^j\,d\alpha\)
for their smoothed prime sum. With \(\mathfrak m\) their minor arcs and
\(\T=\mathbb R/\Z\) of measure one, their H\"older step gives
\[
 (X|A|)^4\ll I_4(\mathfrak m)I_2(\T)^2
              \int_{\T}|K_A(\alpha)|^4\,d\alpha,\qquad
 \int_{\T}|K_A(\alpha)|^4\,d\alpha=\E(A).
\]
Li and Liu's bound \(I_4(\mathfrak m)\ll_\Theta X^{5/2}(\log X)^{100}\)
and Parseval's estimate \(I_2(\T)\ll X\log X\) thus give
\(|A|^4\ll_\Theta\sqrt X(\log X)^{102}\E(A)\) under their zero
hypothesis with \(\Theta<11/12\) \cite[Theorem~1 and Proposition~4.1]{LL}.
Proposition~\ref{prop:energy} proves a bound at each
admissible stride \(q\) and length \(H\), including for totals missing
a representation with one prime in the prescribed interval.
Later preprints state energy bounds of a similar kind. Under GRH,
Karalis and Cleveland \cite[Lemma~8]{KarC} state a lower bound for the
convolution moments of every nonempty set \(B\) of exceptions on an
arithmetic progression of \(m\ge2\) terms in \([N,2N]\), uniformly in
the common difference. For the second moment it gives
\(|B|^4\ll\sqrt m\,(\log 3N)^5\,\E(B)\). With GRH used as above, Droll
\cite[Theorem~1.2]{Droll} states
\(\E_k(A)\ge|A|^{2k}X^{-(29/225+\varepsilon)}\) for every set \(A\) of
exceptions in \([X,2X]\), for fixed \(k\ge1\) and \(\varepsilon>0\) and
all sufficiently large \(X\). Here \(\E_k(A)\) counts the solutions of
\(a_1+\dots+a_k=b_1+\dots+b_k\) in elements of \(A\), so that
\(\E_2=\E\).

For subsets of the squares, Chang \cite{Chang}, following Bourgain,
combined Balog--Szemer\'edi--Gowers and Freiman's theorem with bounds
for squares on progressions to estimate the fourth moment. Sanders
\cite[Theorem~11.7]{Sanders} sharpened this argument using his
Bogolyubov--Ruzsa lemma. Here the inverse argument applies to the
Goldbach exceptions. At stride one, \eqref{eq:energy} forces any set
of nearly \(\sqrt X\)
exceptions in a dyadic interval to have large additive energy.
Balog--Szemer\'edi--Gowers then gives a large subset with a small
difference set. Konyagin's iteration, in the containment form recorded
by Sanders, gives a pair of sets of small relative growth in a finite
model. Their large Fourier coefficients yield a long ordinary progression
which lifts into an iterated sum and difference set of the exceptions.
Averaging translates puts many of the original exceptions on a segment
of this progression. Applying
\eqref{eq:energy} at the stride of that segment gives the contradiction.
For Corollary~\ref{cor:square} the indices are negative prime squares,
whose energy has a direct upper bound.

\paragraph{The exponent \(1/4\).}
An unposted draft of this paper used the torsion-free theorem of
Sanders, which gave exponent \(1/5\)
\cite[Theorem~11.3]{Sanders}. Its general abelian-group form gives
\(1/7\) \cite[Theorem~1.1]{Sanders}. Konyagin's
containment estimate \cite[Proposition~8.5]{Survey} gives every fixed
\(\beta<1/4\) in Theorem~\ref{thm:global}. Under GRH and Theorem~1.4 of
Raghavan's preprint, Section~\ref{sec:inverse} gives a stronger bound.
A digit construction there bounds the saving obtainable from the energy
estimate alone. The exponent \(5\) in Corollary~\ref{cor:square} comes
directly from Proposition~\ref{prop:energy} at stride two.

\paragraph{Changes in version 2.}
Version~2 adds the citations of \cite{ASL,Droll,DrollLean,KarC} in this
section and a sentence on \cite{ASL} to the abstract. It also rewords the
opening of the paragraph on the exponent \(1/4\) above, which in
version~1 described an unposted draft as version~1. The theorems and
their proofs are unchanged.

\section{A prime model at a missing total}\label{sec:model}

Write \(\ee(t)=\exp(2\pi i t)\), \(\T=\mathbb R/\Z\), and use probability
Haar measure on \(\T\). Let \(\vartheta(n)=\log n\) if \(n\) is prime and
zero otherwise. The von Mangoldt function is denoted by \(\Lambda\), the
M\"obius function by \(\mu\), and Euler's totient by \(\varphi\).
As usual \((a,b)\) is the greatest common divisor. For
\(I=[X/10,X/6]\), take \(g=\vartheta\ind_I\). Fix a real smooth
\(0\le W\le1\) supported on \([1/4,1]\), equal to one on \([1/3,9/10]\).
With a star denoting reduced residue classes, put
\[
 c_d(n)=\sum_{u\bmod d}^{*}\ee(un/d),\qquad
 F(n)=\sum_{d\le R}\frac{\mu(d)}{\varphi(d)}c_d(n),\qquad
 f(n)=W(n/X)(\vartheta(n)-F(n)).
\]
The term at \(d=1\) is one. All these weights are real, since the unit
residues are closed under negation. We use \((f*g)(v)=\sum_n f(v-n)g(n)\).

For \(y\ge2\) we will use the estimates
\begin{equation}\label{eq:phi}
 \sum_{d\le y}\frac1{\varphi(d)}\ll\log(2y),\qquad
 \sum_{d\le y}\frac{\mu^2(d)d}{\varphi(d)^2}\ll\log(2y).
\end{equation}
Indeed, for \(j=1,2\) one has
\((d/\varphi(d))^j=\sum_{s\mid d} b_j(s)\), where \(b_j\) is
multiplicative, supported on squarefree integers, with
\(b_j(p)=(1-1/p)^{-j}-1=O(1/p)\). Summing after division by \(d\)
and using \(\sum_s b_j(s)/s=\prod_p(1+b_j(p)/p)<\infty\) gives both
bounds. Also \(d/\varphi(d)=\sum_{s\mid d}\mu^2(s)/\varphi(s)
\ll\log(2d)\).

Under GRH the prime number theorem in a reduced class \(b\bmod d\)
gives, uniformly for \(t\asymp X,\ d\le R\),
\[
 \sum_{\substack{p\le t\\p\equiv b\bmod d}}\log p
     =t/\varphi(d)+O(\sqrt X L^2).
\]
For \(d\ge3\) this follows from Ernvall-Hyt\"onen and Paloj\"arvi
\cite[Theorem~3]{EHP}. For every \(U\ge2\) the number of higher
prime powers up to \(U\) is at most
\(U^{1/2}+O(U^{1/3}\log(2U))\ll\sqrt U\), by counting the squares
and then the exponents \(3\le j\le\log U/\log 2\).
At \(U=2X\) their total weight is \(O(\sqrt X L)\).
The two reduced classes modulo 3 and the prime 3 together give the
estimate for \(d=1\). Removing the prime 2 gives it for \(d=2\).
In particular \(\sum_{p\le x}\log p\sim x\) and
\(\pi(x)\sim x/\log x\) by partial summation.

For \(X/2\le v\le X\) and \(p\in I\), the cutoff equals one at
\((v-p)/X\). Every such prime is prime to \(d\le R\) for large \(X\).
Summing the defining exponential sum over reduced \(b\) gives
\(\sum_b^* c_d(v-b)=\mu(d)c_d(v)\), since \(c_d(u)=\mu(d)\)
when \((u,d)=1\). To control the errors, M\"obius inversion in the
coprimality condition gives \(c_d(t)=\sum_{s\mid(d,t)}s\mu(d/s)\).
A reduced residue modulo \(s\mid d\) has \(\varphi(d)/\varphi(s)\)
reduced lifts modulo \(d\), as follows prime by prime. Consequently
\[
 \frac{1}{\varphi(d)}\sum_{b\bmod d}^{*}|c_d(v-b)|
 \le \sum_{s\mid d}\frac{s}{\varphi(s)},\qquad
 \sum_{d\le R}\sum_{s\mid d}\frac{s}{\varphi(s)}
 \le R\sum_{s\le R}\frac1{\varphi(s)}\ll R\log(2R).
\]
Applying the progression estimate at both endpoints of \(I\)
(a possible endpoint prime costs \(O(L)\)) therefore gives
\begin{equation}\label{eq:mainterm}
 (F*g)(v)=|I|\sum_{d\le R}\frac{\mu^2(d)c_d(v)}{\varphi(d)^2}
          +O\bigl(\sqrt X L^2 R\log(2R)\bigr),
\end{equation}
where \(|I|=X/15\). The error is \(O(X/L)\).

For squarefree \(d\), the Chinese remainder theorem gives
\(c_d(v)=\prod_{p\mid d}c_p(v)\), with \(c_p(v)=p-1\) if \(p\mid v\)
and \(c_p(v)=-1\) otherwise.
In particular \(|c_d(v)|\le (d,v)\). For any fixed \(0<\delta<1/4\),
the pointwise bound \(d/\varphi(d)\ll\log(2d)\) proved above gives
\(\varphi(d)^{-2}\ll d^{-2}\log^2(2d)\ll_\delta d^{-2+\delta}\).
The absolute tail of the series in \eqref{eq:mainterm} is bounded by
\[
 \ll_\delta \sum_{s\mid v}s\sum_{\substack{d>R\\s\mid d}}d^{-2+\delta}
 \ll_\delta R^{-1+\delta}\tau(v).
\]
The inner sum is \(O_\delta(s^{-1}R^{-1+\delta})\), also for \(s>R\).
To see that the divisor count satisfies \(\tau(v)\ll_\delta v^\delta\),
write \(\tau(v)=\prod_{p^\nu\parallel v}(\nu+1)\) and use
\(\nu+1\le p^{\delta\nu}\) for \(p^\delta\ge2\), absorbing the supremum
of \((\nu+1)p^{-\delta\nu}\) at each of the finitely many smaller primes.
Taking, for example, \(\delta=1/10\) makes the tail \(o(1)\) uniformly.
For even \(v\), the completed product is
\[
 2\prod_{p>2}\left(1-\frac1{(p-1)^2}\right)
       \prod_{\substack{p\mid v\\p>2}}\frac{p-1}{p-2}.
\]
The first product converges to a positive constant. Thus for every
missing total specified in Proposition~\ref{prop:energy}, there is an
absolute \(c_0>0\) such that
\begin{equation}\label{eq:sign}
 (f*g)(v)=-(F*g)(v)\le -c_0 X .
\end{equation}

\section{Mean squares on progressions}\label{sec:prefix}

For an interval \(J_0\subset[X/5,2X]\) of starting points write
\(\|u\|_{J_0}^2=X^{-1}\sum_{x\in J_0\cap\Z}|u(x)|^2\).
All the following estimates are uniform in \(J_0\).
For integers \(m,J\ge1\) with \(mJ\le X/20\), set
\[
 U_m(x)=\frac{m}{\varphi(m)}\ind_{(x,m)=1},\qquad
 \Delta_m=\ind_{m>R}\frac{mL}{R^2}+\frac{L^2}{\sqrt X}.
\]
We shall prove the prefix estimate
\begin{equation}\label{eq:prefix}
 \left\|\sum_{j=1}^{J}(\vartheta-F)(x+mj)\right\|_{J_0}^{\,2}
       \ll J L^2+J^2\Delta_m .
\end{equation}

\subsection*{The prime contribution}
For \((b,m)=1\) put
\(\psi(y;m,b)=\sum_{n\le y,\ n\equiv b\bmod m}\Lambda(n)\).
Prachar's original GRH estimate is a weighted mean square for primes
in multiplicative intervals \((y,y+y/U]\), for sufficiently large \(U\)
\cite[\S2, (6), p.~273]{Prachar}. We use the fixed-length formulation
recorded by Goldston and Y{\i}ld{\i}r{\i}m \cite[(1.1)--(1.4),
p.~563]{GY}. Their (1.4) gives, for each modulus throughout the full
range of their (1.3), namely \(Y\ge2\), \(1\le m\le Y\) and \(1\le s\le Y\),
\begin{equation}\label{eq:prachar}
 \sum_{b\bmod m}^{*}\int_Y^{2Y}
 \left|\psi(y+s;m,b)-\psi(y;m,b)-\frac{s}{\varphi(m)}\right|^2\,dy
 \ll sY\log^2(mY).
\end{equation}
Use \(s=mJ\). If \(x\equiv b\bmod m\), the class members in
\((y,y+s]\) for \(x\le y<x+m\) are exactly \(x+m,\ldots,x+mJ\).
The intervals \([x,x+m)\) have disjoint interiors for successive
starts within a class. Their union for \(x\in J_0\) lies in
\([X/5,\,2X+X/20]\), covered by four intervals
\([Y,2Y]\) with \(Y=2^i X/5,\ 0\le i\le3\).
Thus \(m,s\le X/20<Y\) even for a one-term prefix.
Integrating and dividing by \(mX\) bounds the squared norm of
\(\sum_{j\le J}\Lambda(x+mj)-JU_m(x)\) over unit starts by
\(O(JL^2)\). For \(\vartheta\) both terms vanish at nonunit starts,
since any prime \(x+mj\) is larger than \(m\). On unit starts, Cauchy's
inequality bounds the squared cost of removing higher prime powers by
\[
 \frac{J}{X}\sum_{j\le J}\sum_{x\in J_0\cap\Z}
       |(\Lambda-\vartheta)(x+mj)|^2\ll J^2X^{-1/2}L^2 ,
\]
using the higher-prime-power bound of Section~\ref{sec:model} at \(U=3X\).
This proves
\begin{equation}\label{eq:primeprefix}
 \left\|\sum_{j\le J}\vartheta(x+mj)-JU_m(x)\right\|_{J_0}^2
 \ll JL^2+J^2X^{-1/2}L^2.
\end{equation}

One can also see why Prachar's original weight suffices for the
prefixes in Section~\ref{sec:energy}, where \(J\le\sqrt T+2\),
\(T=4H\le X/250\), and \(Y\ge X/5\). Thus \(\log(Y/J)\ge L/2\)
for large \(X\). For \(U\asymp Y/s\) one has
\(\log(mU)=\log(Y/J)+O(1)\), so Prachar's
\(\sigma_0=1/2+O(1/\log(mU))\) gives
\(y^{-1-2\sigma_0}\asymp Y^{-2}\) for \(y\asymp Y\)
\cite[\S2, (1), (5)--(6)]{Prachar}. To pass to length \(s\), let
\(D_b(y,u)\) denote the sum of prime weights in class \(b\) in
\((y,y+u]\) minus \(u/\varphi(m)\). Square
\(D_b(y,s)=D_b(y,u)-D_b(y+s,u-s)\), bound by twice the sum
of the two squares, and average over \(2s\le u\le3s\).
In the two resulting bounds set \(\delta=u/y\) and
\(\delta=(u-s)/(y+s)\), respectively. In each case
\(\delta\asymp s/Y\), \(du\ll Y\,d\delta\), and (6) of \cite{Prachar}
with \(U=1/\delta\) bounds the sum of the integrals in \(y\) by
\(O(Y^2\delta L^2)\). The fixed-length variance is consequently
\(\ll(Y/s)\int_{\delta\asymp s/Y}Y^2\delta L^2\,d\delta\ll sYL^2\).
If necessary, first split the
interval into a fixed number of equal pieces to ensure that \(U\)
exceeds Prachar's absolute lower threshold.

\subsection*{The model contribution}
We use the following elementary form of the large sieve. For distinct
reduced fractions \(\beta\in\T\) with denominators at most \(R\),
and complex coefficients \(a_\beta\), one has
\begin{equation}\label{eq:sieve}
 \sum_{x\in J_1\cap\Z}\left|\sum_\beta a_\beta\ee(x\beta)\right|^2
 \ll X\sum_\beta |a_\beta|^2
\end{equation}
on every interval \(J_1\) of length at most \(3X\). To see this,
majorize its indicator by a translate and dilation by \(X\) of a
fixed nonnegative smooth compactly supported function.
The trivial \(O(X)\) bound for the exponential sum of this weight and
two applications of summation by parts give
\(O(X(1+X\|t\|_{\T})^{-2})\), since the sum of the absolute second
differences is \(O(X^{-1})\).
Here \(\|t\|_{\T}\) is distance to the nearest integer.
Distinct fractions have circular spacing at least \(R^{-2}\ge X^{-1}\),
so the sum of these bounds over \(\beta'\) at \(t=\beta-\beta'\)
is \(O(X)\) for each \(\beta\). Expanding the square and using
\(2|a_\beta a_{\beta'}|\le |a_\beta|^2+|a_{\beta'}|^2\) proves
\eqref{eq:sieve}.

The fractions with \(d\mid m\) have constant phase as \(j\) varies.
Completing the divisor sum gives the progression mean
\[
 \sum_{d\mid m}\frac{\mu(d)}{\varphi(d)}c_d(x)
     =\prod_{p\mid m}\left(1-\frac{c_p(x)}{p-1}\right)=U_m(x).
\]
By orthogonality of the distinct reduced fractions on one period
modulo \(m\), the omitted terms with \(d>R\) have mean square
\(\sum_{d\mid m,\ d>R}\mu^2(d)/\varphi(d)\).
Covering \(J_0\) by complete periods costs an absolute factor
because \(m\le X/20\). There are at most \(m/R\) such divisors, by
the injection \(d\mapsto m/d\), and \(1/\varphi(d)\ll L/R\).
Hence their contribution to the squared norm of the sum of \(J\)
terms is \(O(J^2\ind_{m>R}mL/R^2)\).

For \(d\nmid m\), apply \eqref{eq:sieve} in \(x\) to the average
over \(j\). Write a squarefree \(d=ev\), \(e=(d,m)\), \(v>1\).
Then \((v,m)=1=(e,v)\), and cancelling \(e\) maps the unit
numerators of \(um/d\bmod1\) onto the unit numerators modulo \(v\),
each with multiplicity \(\varphi(e)\). For
\(A_J(t)=J^{-1}\sum_{j=1}^J\ee(jt)\), we have
\[
 \sum_{w\bmod v}^{*}|A_J(w/v)|^2\ll v/J.
\]
If \(v\ge J\), summing over all residues gives \(v/J\) by
orthogonality. If \(1<v<J\), the geometric sum bound gives
\(O(v^2/J^2)\) after summing the inverse squares of
\(\min(w,v-w)\) for \(1\le w<v\).
Thus the sum of squared coefficients in \eqref{eq:sieve} is at most
\[
 \ll\frac1J\sum_{e\mid m}\frac{\mu^2(e)}{\varphi(e)}
              \sum_{v\le R}\frac{\mu^2(v)v}{\varphi(v)^2}
 \ll \frac{L^2}{J}
\]
by \eqref{eq:phi} and \(\sum_{e\mid m}\mu^2(e)/\varphi(e)
=m/\varphi(m)\). Multiplying by \(J^2\) and combining the two
parts of the model with \eqref{eq:primeprefix} proves \eqref{eq:prefix}.
We shall also use the global masses
\begin{equation}\label{eq:mass}
 \frac1X\sum_{n\in\Z}|f(n)|^2\ll L,\qquad
 \frac1X\sum_{n\in\Z}|g(n)|^2\ll L .
\end{equation}
For the primes this follows from \(\sum_{p\le X}\log p\ll X\). For
\(F\) on the support of \(W\), use \eqref{eq:sieve} and the squared
coefficient sum \(\sum_{d\le R}\mu^2(d)/\varphi(d)\ll L\).

\section{From progressions to additive energy}\label{sec:energy}

Let \(a,q,H\) satisfy the hypotheses of Proposition~\ref{prop:energy}.
Put \(T=4H\), and for \(\alpha\in\T\) define
\[
 F_x(\alpha)=\frac1T\sum_{i=1}^T f(x+qi)\ee(i\alpha),\qquad
 K_f(\alpha)=\frac1X\sum_{x\in\Z}|F_x(\alpha)|^2.
\]
We first prove the uniform bounds
\begin{equation}\label{eq:fourier}
 \sup_{\alpha\in\T} K_f(\alpha)\ll
 \begin{cases}
    L^9/\sqrt H &\text{for every admissible }q,H,\\
    L^2/\sqrt H &\text{if }q\sqrt T\le R.
 \end{cases}
\end{equation}
Only \(x\in J_*=[X/4-qT,X]\) can contribute. As \(qT\le X/250\),
all translates of \(J_*\) by integers between \(-q\sqrt T\) and
\(qT\) lie in \([X/5,2X]\).
Put \(Q=\lfloor\sqrt T\rfloor\). The \(Q+1\) points
\(0,\alpha,\ldots,Q\alpha\), counted with multiplicity, have a
circular gap of length at most \(1/(Q+1)<1/\sqrt T\).
Subtracting the indices at its ends
gives \(\alpha=c/r+\eta\bmod1\) with \(1\le r\le Q\) and
\(|\eta|<1/(r\sqrt T)\).
Divide \([1,T]\cap\Z\) into \(\lceil T/(r\sqrt T)\rceil\) consecutive
blocks as equally as possible. Each block length \(h\asymp r\sqrt T\).

In any prefix of a block, split the indices \(i\) into residue
classes modulo \(r\). On each class \(\ee(ci/r)\) is constant.
For a nonempty class write the arguments as \(x+q(i_0-r)+mj\),
\(1\le j\le J\), with \(i_0\) its first index and \(m=qr\).
Here \(J\le h/r+1\le\sqrt T+2\) by the balanced block lengths,
\(mJ\le q(h+r)\le 2qT<X/20\), and the
translated starts are in the range of \eqref{eq:prefix}. The triangle
inequality for \(\|\cdot\|_{J_*}\), followed by \eqref{eq:prefix} on
the translated intervals, shows that each rationally phased block
prefix of \(\vartheta-F\) has norm at most
\[
 C h\left(L\sqrt{r/h}+\sqrt{\Delta_m}\right).
\]
Indeed \(\sum_{\rm classes}\sqrt J\le\sqrt{rh}\) and
\(\sum_{\rm classes}J\le h\), including partial blocks.
Restore the weight \(w_i(x)=W((x+qi)/X)\ee(i\eta)\) by summation by
parts within the block. Its supremum is at most one and
\(\sum_i\sup_x|w_{i+1}(x)-w_i(x)|\ll h(q/X+|\eta|)\ll1\).
The norm bound thus also holds for the weighted block. Summing in
norm over the blocks and dividing by \(T\) gives
\[
 K_f(\alpha)\ll L^2/\sqrt T+\Delta_{qr}.
\]
Since \(qr\le q\sqrt T\le X/(250\sqrt T)\) and
\(R\asymp\sqrt X/L^4\), the discarded divisors cost at most
\(O(L^9/\sqrt T)\). They contribute zero when \(q\sqrt T\le R\).
Also \(X^{-1/2}\le T^{-1/2}\). This proves \eqref{eq:fourier}.

To recover the missing totals, reflect the other prime weight about
\(a\) and form
\[
 G_x(\alpha)=\frac1T\sum_{j=1}^T g(a-x-qj)\ee(j\alpha),\qquad
 V(\alpha)=\frac{T}{X}\sum_{x\in\Z}F_x(\alpha)\overline{G_x(\alpha)}.
\]
All sums are finite. With \(t_+=\max(t,0)\), using
\(\widehat V(k)=\int_{\T}V(\alpha)\ee(-k\alpha)\,d\alpha\) gives
\begin{equation}\label{eq:coeff}
 \widehat V(k)=(1-|k|/T)_+\, (f*g)(a+qk)/X .
\end{equation}
Indeed \(i-j=k\), and upon setting \(n=x+qi\) the second factor
becomes \(g(a+qk-n)\). There are \((T-|k|)_+\) such pairs.

Write \(K_g=X^{-1}\sum_x|G_x|^2\). By orthogonality in \(\alpha\),
translation in \(x\) and \eqref{eq:mass},
\[
  \int_{\T}K_f=\frac{1}{XT}\sum_n|f(n)|^2\ll\frac LT,\qquad
  \int_{\T}K_g=\frac{1}{XT}\sum_n|g(n)|^2\ll\frac LT .
\]
Pointwise Cauchy gives \(|V|\le T\sqrt{K_fK_g}\).
Integrating once and then squaring before integration yields
\[
 \|V\|_1\ll L,\qquad \|V\|_2^2\ll TL\sup_\alpha K_f(\alpha).
\]
H\"older interpolation therefore gives
\begin{equation}\label{eq:interpolate}
 \|V\|_{4/3}^{\,4}\le \|V\|_1^2\|V\|_2^2
          \ll T L^3 \sup_\alpha K_f(\alpha).
\end{equation}
For \(k\in D\) the taper in \eqref{eq:coeff} is at least \(3/4\).
By \eqref{eq:sign} all the corresponding coefficients are real and
at most \(-3c_0/4\). Put \(S_D(\alpha)=\sum_{k\in D}\ee(k\alpha)\).
Then
\[
 \tfrac34 c_0|D|\le\left|\int_{\T}V\overline{S_D}\right|
 \le \|V\|_{4/3}\|S_D\|_4,\qquad \|S_D\|_4^4=\E(D),
\]
the last identity following by expansion and orthogonality.
Equations \eqref{eq:fourier} and \eqref{eq:interpolate} give the
factor \(L^{12}\) in \eqref{eq:energy} and \(L^5\) when
\(q\sqrt T\le R\). This proves
Proposition~\ref{prop:energy}.

\section{A progression through the exceptional set}\label{sec:inverse}

Assume \GRH. Put \(L=\log X\) and let \(z\) count the exceptions in
\([X/2,X]\). We use the following reduction for two choices of \(u=u(X)\).
Suppose that
\begin{equation}\label{eq:contrary}
 z\ge \sqrt X e^{-u},\qquad 1\le u=o(L).
\end{equation}
Put \(H_0=\lfloor X/2000\rfloor\). Partition the integers in the
interval into \(O(1)\) consecutive blocks of at most \(H_0\) integers.
Some block contains a set \(A_0\) of \(z_0\gg z\) exceptions. Apply
Proposition~\ref{prop:energy} with \(q=1,\ H=H_0\) to their offsets
from the start of the block. Translation preserves energy, so
\[
 \E(A_0)\ge z_0^3/K,\qquad K=\max\{2,C_0 L^{12}\sqrt X/z_0\}
\]
for an absolute \(C_0\). The quantitative Balog--Szemer\'edi--Gowers
theorem of Reiher and Schoen \cite[Theorem~1.2, with \(\varepsilon=1/4\)]{RS}
gives \(B\subset A_0\) with \(b=|B|\gg z_0K^{-1/2}\) and
\(|B-B|\le K'b\), where \(K'=C_1K^4\ge2\) for an absolute \(C_1\).
Put \(k=\log(2K')+\log(2L)\). Then \eqref{eq:contrary} gives
\begin{equation}\label{eq:k}
 k\ll u+\log(2L),\qquad \log b\ge \tfrac12L-O(u+\log(2L)).
\end{equation}
Write \(jB\) for a \(j\)-fold sumset, with \(0B=\{0\}\).
The Pl\"unnecke--Ruzsa inequality \cite[Theorem~1.2]{Petridis}, with
base set \(-B\) and summand \(B\), gives
\(|jB-\ell B|\le(K')^{j+\ell}b\) for \(j,\ell\ge0,\ j+\ell\ge2\).

For any nonempty \(V\subseteq B\) and any integer arithmetic progression
\(P\) of \(T_0\) distinct terms, we have
\[
             \sqrt{T_0}\ll L^{12}\frac{|V-P|}{|V|}.
\]
Indeed, orient \(P\) to have positive stride \(q\) when \(T_0>1\).
If \(q>H_0\), a translate meets the block containing \(B\) at most once.
Otherwise its intersection with the block consists, when nonempty, of
\(H\le T_0\) consecutive terms with \(qH\le H_0+q\le X/1000\).
Use the first such term as origin and take the indices \(D\) of the
members of \(V\) on this segment. Every indexed total is an even
exception in \([X/2,X]\). By \eqref{eq:energy} and \(\E(D)\le|D|^3\),
each translate contains \(O(L^{12}\sqrt{T_0})\) members of \(V\).
This also holds for \(T_0=1\). Sum over \(t\in V-P\) using
\(\sum_t|V\cap(t+P)|=|V|T_0\) to obtain the claim.

\begin{proof}[Proof of Theorem~\ref{thm:global}]
Fix \(0<\gamma<1/4\) and take \(u=L^\gamma\) in \eqref{eq:contrary}.
Put \(s=\lceil k\rceil\). By Bertrand's postulate there is a prime
\(p\) between \(2|sB-sB|\) and \(4|sB-sB|\). Ruzsa's modelling
lemma in Croot, \L aba and Sisask \cite[Proposition~5.1]{CLS}, applied
to \(B,\{0\}\) at order \(s\), gives a subset \(B_0\subset B\) of size
at least \(b/(2s)\) and a Freiman \(s\)-isomorphism from \(B_0\) onto
\(A\subset G=\Z/p\Z\). This bijection preserves equalities of \(s\)-term
sums in both directions. Padding by a fixed element gives the same
property at every lower order. In particular,
\[
 \log p\gg L,\qquad \log(p/|A|)\ll sk,\qquad |A+A|/|A|\le 2s(K')^2.
\]
Here \(p\ge2b\), \(p/|A|\le8s(K')^{2s}\), and
\(|A+A|=|B_0+B_0|\le(K')^2b\).

Apply Konyagin's iteration in Sanders' survey
\cite[Proposition~8.5, from Proposition~8.3 and Corollary~8.4]{Survey}
to \(A\) in \(G\). Since \(\log(2s(K')^2)\ll k\), it gives symmetric
sets \(S,T\) containing zero and an integer \(r\ge1\) such that
\[
 \begin{gathered}
 A-A\subset S\subset r(A-A),\qquad |S+T|\le C|S|,\\
 r\ll(\log(2k))^a,\qquad
 \log(|S|/|T|)\ll k^3(\log(2k))^a
 \end{gathered}
\]
with absolute \(C\ge1\) and \(a>0\). Some \(y\in S+T\) has at least
\(|T|/C\) representations as a sum. Then \(U=(T\cap(y-S))-y\)
lies in \(S\), has size at least \(|T|/C\), and satisfies
\(|S+U|\le C|S|\). Since \(|S|\ge|A|\) and \(s=\lceil k\rceil\),
\(\log(2p/|U|)\ll k^3(\log(2k))^a\).

We use the large spectrum as in \cite[proof of Theorem~6.2]{CLS}.
Give \(G\) probability measure, write \(*\) for its convolution and
\(\widehat g(\xi)=p^{-1}\sum_x g(x)\ee(-\xi x/p)\). For nonempty \(W\)
put \(\mu_W=p\ind_W/|W|\). Define
\[
 g=\ind_{S+U}*\mu_{-S},\qquad F=g*\mu_{-U}.
\]
Then \(g=1\) on \(U\), \(F(0)=1\), and
\(\operatorname{supp}F\subset S+U-S-U\subset4S\).
Cauchy--Schwarz and Parseval give
\(\sum_\xi|\widehat g(\xi)|\le\sqrt{|S+U|/|S|}\le\sqrt C\).
Take \(\rho=1/(8\sqrt C)\). By Chang's lemma
\cite[Lemma~4.36]{TV}, the frequencies with \(|\widehat\mu_U(\xi)|\ge\rho\)
lie among the sums \(\sum_{i=1}^d\epsilon_i\lambda_i\),
\(\epsilon_i\in\{-1,0,1\}\), for \(d\ll\log(2p/|U|)\).
We may take \(d\ge1\). If \(t\in G\) satisfies
\(\|\lambda_i t/p\|_{\T}\le c_0/(d+1)\) for all \(i\), where
\(\|\cdot\|_{\T}\) is distance to the nearest integer, then
\[
             |F(t)-1|\le(2\pi c_0+2\rho)\sqrt C\le\tfrac12
\]
for a sufficiently small absolute \(c_0>0\). Indeed, in Fourier
inversion \(|\ee(\xi t/p)-1|\le2\pi c_0\) on those sums, and
\(|\widehat\mu_{-U}(\xi)|<\rho\) off the large spectrum.
Thus every such \(t\) belongs to \(4S\).

Put \(m=\lfloor(p-1)^{1/d}\rfloor\). Among the \(p\) points
\((\lambda_i x/p)_{i=1}^d\) of \(\T^d\), two indices lie in the same
one of \(m^d<p\) equal boxes. Their difference \(v\ne0\) satisfies
\(\|\lambda_i v/p\|_{\T}\le1/m\) for all \(i\).
The multiples \(jv\), \(0\le j\le\lfloor c_0m/(d+1)\rfloor\), all
belong to \(4S\) and are distinct since \(p\) is prime and \(c_0<1\).
Their number \(T_0\) satisfies
\begin{equation}\label{eq:long}
 \log T_0\ge \frac{\log p}{d}-O(\log(2d)),\qquad
 d\ll k^3(\log(2k))^a .
\end{equation}
In particular \(T_0\to\infty\), since \eqref{eq:k} gives \(d\log(2d)=o(L)\).

Put \(h=4r\), so that \(4S\subset hA-hA\). For large \(X\) one has
\(4h=16r\le s\), since \(k\ge\log(2L)\). To lift \(hA-hA\), replace
each summand in a representation by its inverse image in \(B_0\).
Equality of two differences is an equality of \(2h\)-term sums, so the
lift is well-defined and injective. The relation between three
consecutive terms, \(jv+(j+2)v=2(j+1)v\), becomes an equality of
\(4h\)-term sums on moving negative summands across. It therefore
lifts too. This gives an ordinary integer progression \(P\subset
hB_0-hB_0\) of \(T_0\) distinct terms. As in Sanders' proof of
Proposition~2.5 in \cite{Survey}, the containment in Proposition~8.5 gives
\[
       |B-P|\le |(h+1)B-hB|\le(K')^{8r+1}b.
\]
The translate estimate above with \(V=B\) gives
\(\log T_0\ll rk+\log L\). Together with \eqref{eq:long} this yields,
for an absolute \(a_1>0\),
\[
  L\ll d\bigl(rk+\log L+\log(2d)\bigr)
     \ll k^4(\log(2k))^{a_1}.
\]
By \eqref{eq:k}, \(k\ll L^\gamma\), so \(4\gamma<1\) gives a
contradiction. The powers of \(\log(2k)\) in the containment estimate
account for the strict inequality in the exponent.

For a fixed \(\beta<1/4\) choose \(\max\{0,\beta\}<\gamma<1/4\).
Sum the dyadic bounds with upper endpoints \(Y=X/2^j\ge X^{1/3}\).
Here \((\log Y)^\gamma\ge(L/3)^\gamma\ge L^\beta\) for large \(X\)
and \(\sum_j\sqrt{X/2^j}\ll\sqrt X\). The remaining integers contribute
\(O(X^{1/3})\). This proves \eqref{eq:global}, with the implied constant
covering bounded \(X\). Any fixed positive \(\beta<1/4\) gives the
logarithmic consequence.
\end{proof}

\paragraph{Conditional remark on Raghavan's covering theorem.}
Assume \GRH. Assume also Theorem~1.4 of Rushil Raghavan's unrefereed
preprint \emph{Improved bounds for the Freiman--Ruzsa theorem}
\cite[version~2]{Raghavan}. Then there are absolute \(c,C>0\) such
that for \(X\ge16\),
\[
        E(X)\le C\sqrt X\exp\!\left\{-c\,
                 \frac{\sqrt{\log X}}{\log\log X}\right\}.
\]
To see this, take \(u=\eta\sqrt L/\log L\) in \eqref{eq:contrary},
with \(0<\eta\le1\) fixed for now. Since \(|B+B|\le(K')^2b\), the
assumed theorem covers \(B\) by at most \(e^f\) translates of a convex
coset progression \(M\) of dimension \(D\le f\) and size \(|M|\le e^f b\),
where \(f=C_2k\log(2k)\). Here we have used the covering function
\(O(\log(3K)\log\log(3K))\) of \cite[Question~1.2 and Theorem~1.4]{Raghavan}
at \(K=(K')^2\).
By \cite[Definition~2.6]{Raghavan}, \(M=\phi(Q\cap\Lambda)\),
where \(Q=-Q\) is a convex body, \(\Lambda=\Z^D\), and
\(\phi:\Lambda\to\Z\) is a homomorphism. Finiteness of \(M\) makes
its subgroup trivial in \(\Z\). One translate \(x+M\) meets \(B\) in a set \(V\) of size
at least \(e^{-f}b\), so \(|M|\ge e^{-f}b\).

For clarity, restrict the body and lattice to the real span of
\(Q\cap\Lambda\), using its dimension for \(D\). The body then has
interior in this span, since it contains a spanning set and its
negatives. For \(a,t>0\) choose a maximal family of points
\(y\in aQ\cap\Lambda\) with the interiors of \(y+(t/2)Q\) disjoint.
These translates lie in \((a+t/2)Q\), so volume bounds their number by
\((1+2a/t)^D\). Maximality and symmetry cover \(aQ\cap\Lambda\)
by the same number of translates of \(tQ\cap\Lambda\).
Taking \(a=2,t=1\) and applying \(\phi\) gives \(|M+M|\le5^D|M|\).
Taking \(a=1,t=1/n\) shows that if \((2n+1)^D<|M|\), then
\(\phi((Q/n)\cap\Lambda)\) contains some \(q\ne0\), since otherwise
those translates would cover \(M\) by at most \((2n+1)^D\) points.
By convexity and symmetry \(P=\{jq:|j|\le n\}\subset M\).

By \eqref{eq:k}, \(f\ll\eta\sqrt L\) for sufficiently large \(X\)
depending on \(\eta\), with an absolute implied constant. Also
\(\log|M|\ge\log b-f\ge L/2-o(L)\), so \(D\ge1\) and
\(|M|^{1/D}\to\infty\). Set \(n=\lfloor|M|^{1/D}/4\rfloor\). The
progression above has \(T_0=2n+1\) distinct terms and
\(\log T_0\ge D^{-1}\log|M|-O(1)\). Since \(V\subset x+M\) and
\(P\subset M=-M\), we have \(|V-P|/|V|\le 5^De^{2f}\).
Our translate estimate now gives \(\log T_0\ll f+\log L\).
It follows that \(\log b\ll f^2+f\log L\), with absolute constants.
For sufficiently small fixed \(\eta>0\) this contradicts
\(\log b\ge L/2-o(L)\). Summing dyadically as above gives the
asserted bound, since \(\sqrt{\log Y}/\log\log Y\ge\sqrt{L/3}/\log L\)
for \(X^{1/3}\le Y\le X\) and \(X\) large.

\paragraph{Limits of the progression energy estimate.}
Let \(X\) be large and \(L=\log X\). Fix \(\nu\in\{10,24\}\) and
\(\delta>0\), and take a prime \(s\in[\delta L^\nu,2\delta L^\nu]\). Put
\(n=\lfloor\log(X/4)/\log s\rfloor\), \(d=\lfloor(\sqrt s+1)/2\rfloor\),
and form the integers with \(n\) base-\(s\) digits in
\(\{0,\ldots,d-1\}\), allowing leading zeros. Keep the more numerous
parity class (either in a tie) and translate by the integer of matching
parity among \(\lceil X/2\rceil,\lceil X/2\rceil+1\).
This gives a set of even integers in \([X/2,X]\), of size between
\(d^n/2\) and \(d^n\). Since \(n\log s=L+O(\log s)\) and
\(\log d=\tfrac12\log s-\log2+O(s^{-1/2})\), its size is
\[
       \sqrt X\exp\!\left\{-\left(\frac{\log2}{\nu}+o(1)\right)
                                  \frac{L}{\log L}\right\}.
\]
Suppose \(a+qj\) lies in this set for every \(j\in D\subset[-H,H]\cap\Z\),
where \(a\in\Z\) and \(q,H\ge1\) are integers. Write \(q=s^v q'\) with
\(s\nmid q'\), and take the least \(m\) with \(s^m>4H\).
Each \(q(j-j')\) has signed base-\(s\) digits in \([-(d-1),d-1]\)
obtained by termwise subtraction, padded with zeros. Its first \(v\)
digits vanish successively on reduction modulo \(s\). Its next \(m\)
digits determine \(q'(j-j')\bmod s^m\), hence \(j-j'\) itself by
invertibility and \(|j-j'|\le2H\). Consequently
\[
 |D-D|\le(2d-1)^m\le s^{m/2}\le2\sqrt{sH},\qquad
 |D|^4\le |D-D|\E(D)\le 2\sqrt{2\delta}\,L^{\nu/2}\sqrt H\,\E(D),
\]
by Cauchy--Schwarz on the difference counts. The choice \(\nu=24\)
gives the factor \(L^{12}\) in \eqref{eq:energy}. With \(\nu=10\)
the example satisfies even the \(L^5\) bound at every stride. The union of
these examples at \(X=8^j\) has the same bounds, since each dyadic
interval meets at most one example and its upper endpoint is then
comparable to \(X\). Thus an exponent growing faster than \(L/\log L\)
in the exponential saving requires information beyond these energy bounds.

\section{Prime-square shifts of a prescribed total}\label{sec:square}

\begin{proof}[Proof of Corollary~\ref{cor:square}]
In Proposition~\ref{prop:energy} take \(X=a=N,\ q=2,\ H=M^2\).
The upper bound on \(M\) ensures \(2M^2\le N/1000\) and
\(4M=2q\sqrt H\le R\) for large \(N\). Thus every \(N-2\ell^2\)
under consideration lies in \([N/2,N]\). Let \(D\) consist of
\(-\ell^2\) for the primes \(\sqrt M<\ell\le M\) for which this
even total has no representation with \(p_1\in[N/10,N/6]\).
The second bound of Proposition~\ref{prop:energy} gives
\begin{equation}\label{eq:squareenergy}
       |D|^4\ll L^5 M\,\E(D).
\end{equation}

We use the fourth moment of prime squares in Languasco and
Zaccagnini \cite[Lemma~5]{LZ}. In their normalization, for integers \(Y\ge 2\),
\[
 \int_{\T}\left|\sum_{n\ge1}\Lambda(n)\exp(-n^2/Y)\ee(n^2\alpha)
              \right|^4\,d\alpha\ll Y(\log(2Y))^2 .
\]
By orthogonality this counts equal sums of two squares with
nonnegative weights. At \(Y=M^2\), every occurrence of a prime
\(\sqrt M<\ell\le M\) has weight at least \(e^{-1}(\log M)/2\).
Each quadruple in \(\E(D)\) is therefore counted with weight
\(\gg(\log M)^4\), since changing all four signs preserves the
equation. Consequently
\[
 \E(D)\ll\frac{M^2}{(\log(2M))^2},\qquad
 |D|^4\ll \frac{L^5 M^3}{(\log(2M))^2}.
\]
There are at most \(\sqrt M\) additional primes to consider.
Dividing by \(\pi(M)\asymp M/\log(2M)\), the proportion of
exceptions to the claimed representation is at most
\[
 \ll \frac{\log(2M)}{\sqrt M}
     +\left(\frac{L^5(\log(2M))^2}{M}\right)^{1/4}.
\]
This tends to zero under the stated condition. For the displayed
choice of \(M\), one has \(\log M\sim5\log L\), so the bound is
\(O((\log\log L)^{-1/4})=O((\log\log\log N)^{-1/4})\).
The partner prime satisfies
\(p_2=N-2\ell^2-p_1\ge N/2-N/6=N/3>p_1\).
\end{proof}

The quadruples \((u,v,u,v)\) give \(\E(D)\ge |D|^2\).
At \(M\asymp L^5(\log M)^2\), inequality \eqref{eq:squareenergy} is
therefore compatible with \(|D|\) a fixed positive fraction of
\(\pi(M)\). The diverging factor in Corollary~\ref{cor:square} gives
the vanishing proportion.

\paragraph{Remark.}
L.~Alp\"oge has \href{https://alpo.ge/remark.pdf}{announced a proof of GRH},
formalised in Lean. If the announced proof is correct, the theorems of
this paper would then hold unconditionally.

\end{document}